\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Automatic traciality at finite couplings and quantitative obstructions to hypertraces},pdfauthor={Zhenyu Sun}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem*{thma}{Theorem A}
\newtheorem*{thmb}{Theorem B}
\newtheorem*{thmc}{Theorem C}
\newcommand{\one}{\mathbf{1}}
\newcommand{\C}{\mathbb C}
\newcommand{\II}{\mathrm{II}_1}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\N}{\mathcal N}
\newcommand{\M}{\mathcal M}
\newcommand{\E}{\mathcal E}
\newcommand{\A}{\mathcal A}
\newcommand{\End}{\operatorname{End}}
\newcommand{\out}{\operatorname{out}}
\newcommand{\inc}{\operatorname{in}}
\newcommand{\sech}{\operatorname{sech}}
\title{Automatic traciality at finite couplings and\\quantitative obstructions to hypertraces}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In a nondegenerate atomic representation of a finite-index subfactor~$N\subset M$, finite coupling constants determine the expectation on each multiplicity space. In particular, the coupling trace is invariant.

For extremal inclusions, the minimum defect of invariance of~$M$-central states on the atomic relative commutant, when such states exist, is the infimum of~$\ell^1$ distances between two edge distributions. A hypertrace forces the squared graph norm to equal the index. A locally trivial example shows that extremality is essential.

For irreducible inclusions of index strictly between four and the first squared graph norm above four, we compute a sharp uniform lower bound for this infimum using the two-step walk on columns. At index~$401/100$ the bound exceeds~$0.08327284$. We classify scalar partition probabilities in this interval. For indices between four and the root above four of~$x^3-5x^2+4x-1=0$, with both endpoints excluded, a scalar partition into three nonzero projections exists exactly for irreducible inclusions. We also realize all even cycles at every finite index greater than four.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

A representation of a subfactor on an atomic inclusion carries two kinds of numerical data. Module dimensions assign a size to each vertex of the inclusion graph. The conditional expectation assigns probabilities to its edges. Popa asked whether finiteness of the dimensions forces the expectation to preserve a semifinite trace~\cite[\S 6.1.2, p.~205]{Popa}. The issue is local. The dimension of a row determines a sum over its incident edges, whereas trace preservation requires a separate identity on every copy of every column.

Let~$N\subset M$ be a unital inclusion of~$\II$ factors with normalized trace~$\tau$, trace-preserving expectation~$E_N$ and finite Jones index~$\lambda=[M:N]$. We consider commuting squares in which the factors embed normally and unitally in the respective atomic algebras
\begin{equation*}
 \N=\bigoplus_{i\in I} B(K_i)
 \quad\subset^{\E}\quad
 \M=\bigoplus_{j\in J} B(H_j)\,.
\end{equation*}
The sums are von Neumann algebra direct sums. The embeddings agree on~$N$, and the faithful normal conditional expectation~$\E:\M\to\N$ restricts to~$E_N$ on~$M$. A square is \emph{nondegenerate} if the linear span of~$M\N$ is ultraweakly dense in~$\M$. We call such a square a \emph{representation}, following the definition of a~$W^*$-representation in~\cite[\S 3.1]{Popa} for extremal inclusions and using the same terminology without extremality when indicated by the hypotheses.

Let~$G=(g_{ij})$ be the matrix of multiplicities of~$K_i$ in~$H_j$ as a representation of~$\N$. It is the incidence matrix between the two colors of the graph. The coupling constants and their associated traces are
\begin{equation*}
 s_i=\dim_N K_i\,,\qquad t_j=\dim_M H_j\,,\qquad
 T_s=\sum_i s_i\Tr_{K_i}\,,\qquad T_t=\sum_j t_j\Tr_{H_j}\,,
\end{equation*}
where~$\Tr$ denotes ordinary unnormalized trace. We define~$T_s,T_t$ when all couplings are finite. No uniform bound on them is required.

\begin{thma}
Every representation with finite couplings is canonically tracial. More precisely, the density of~$\E$ on the multiplicity space over~$(i,j)$ is~$(t_j/s_i)I_{g_{ij}}$ whenever~$g_{ij}>0$. In particular~$T_t|_{\N}=T_s$ and~$T_t\circ\E=T_t$.
\end{thma}

This answers Popa's question in the sense of~\cite[Definition 3.4.3]{Popa}. Popa proved~$Gt=s$ and~$G^{\mathsf T}s=\lambda t$ and treated finite graphs and exact representations~\cite[Proposition 3.4.2 and \S 3.8]{Popa}. In Section~\ref{sec:rows} we compress a single coordinate projection in~$L^2(M)\otimes_N K_i$ to~$K_i$. Its module trace also measures the defect in a degenerate square.

\subsection{Hypertraces}

A state~$\varphi$ on~$\M$ is~\emph{$M$-central} if~$\varphi(xZ)=\varphi(Zx)$ for~$x\in M$, $Z\in\M$. A hypertrace is an~$M$-central state satisfying~$\varphi\circ\E=\varphi$. We allow singular states. Popa proved that for a tracial representation of an extremal subfactor, existence of a hypertrace forces~$\|G\|^2=\lambda$~\cite[Theorems 5.3--5.4]{Popa}. A comparison of two probability laws on edges removes the traciality hypothesis from this implication.

\begin{thmb}
Let~$N\subset M$ be extremal and fix any representation. Put~$\rho=\|G\|/\sqrt\lambda$. There is a self-adjoint contraction~$D\in\N'\cap\M$ such that every~$M$-central state satisfies
\begin{equation*}
 (\varphi\circ\E-\varphi)(D)\ge 2(1-\rho)\,.
\end{equation*}
When such states exist, the minimum of~$\|(\varphi\circ\E-\varphi)|_{\N'\cap\M}\|$ is zero if and only if~$\rho=1$.
\end{thmb}

For Theorem~B, start with a finitely supported column distribution and record the edges used to enter and leave a row. The infimum of the~$\ell^1$ distances between their laws gives the minimum restricted defect when central states exist (Theorem~\ref{prop:separate}). Separation gives one test even for states assigning zero mass to each column.

\subsection{The range above four}

Let~$\lambda_*=4.026417\ldots$ and~$\lambda_\infty=4.079595\ldots$ be the respective roots above four of
\begin{equation*}
 x(x-1)^2(x-3)(x-4)=1\qquad\text{and}\qquad x^3-5x^2+4x-1=0\,.
\end{equation*}
Section~\ref{sec:graphs} identifies the exceptional indices~$\lambda_6=\lambda_*<\lambda_7<\cdots$ tending to~$\lambda_\infty$ in~\eqref{eq:limit}--\eqref{eq:exceptions}. Within~$(4,\lambda_\infty)$, finite tree components can occur only at these indices.

\begin{thmc}
Suppose~$N\subset M$ is irreducible and~$4<\lambda<\lambda_\infty$ with~$\lambda\ne\lambda_n$ for~$n\ge6$. Put~$\cosh\beta=(\lambda-2)/2$ with~$\beta>0$. For every representation there is a self-adjoint contraction~$D\in\N'\cap\M$ such that all~$M$-central states satisfy
\begin{align*}
 \|\varphi\circ\E-\varphi\|&\ge(\varphi\circ\E-\varphi)(D)\ge L(\lambda)\,,\\
 L(\lambda)&=\frac4\lambda\min_{m\in\mathbb Z_{\ge1}}
 \frac{\cosh(m\beta)+\cosh\beta}{\sinh(m\beta)/\sinh\beta+m}\,.
\end{align*}
In particular~$L(401/100)>0.08327284$.
\end{thmc}

Here~$\|G\|=2$. Theorem~B gives order~$\lambda-4$, while~\eqref{eq:asym} gives order~$\sqrt{\lambda-4}$ and the leading constant. The integer~$m$ counts consecutive columns on a weighted line. At index~$401/100$ the minimizing interval has~$24$ columns. Sharpness concerns the restriction to~$\N'\cap\M$ when central states exist. The realization in Section~\ref{sec:partitions} uses~\cite[Theorem A]{Cac}.

Theorem~C excludes a hypertrace on the universal exact finite-coupling representation~\cite[\S 5.7]{Popa} in this range. A hyperfinite~$A_\infty$ subfactor here, if one exists, would contradict~\cite[Conjecture 6.2.2]{Popa}.

Sections~\ref{sec:build} and~\ref{sec:partitions} extend a partition of unity with~$E_N(f_l)=q_l\one$ to a tree. For~$4<\lambda<\lambda_*$ the only possible tuple with three or more positive entries is~$(1,1,\lambda-2)/\lambda$ up to permutation. Its realization for irreducible inclusions uses C\'aceres's relative dimension theorem~\cite{Cac}. For the longer interval~$(4,\lambda_\infty)$, a discrepancy between two normalized traces rules out every three-member partition for a reducible inclusion, including at the exceptional indices. The cycles of Section~\ref{sec:cycles} require only the endpoints in~\cite[Theorem 5.2]{RD}.

\section{Row unitaries and coupling traces}\label{sec:rows}

We first allow the commuting square to be degenerate. In each column, decompose the action of~$\N$ into copies of its defining representations. An edge~$e:i\to j$ labels an isometry~$V_e:K_i\to H_j$ onto one such copy. Write~$\out(i)$ and~$\inc(j)$ for the sets of edges at a row and a column, respectively. For fixed~$j$ the ranges of the~$V_e$, $e\in\inc(j)$, are orthogonal and exhaust~$H_j$. In particular each~$V_e$ intertwines the actions of~$N$.

After a change of orthonormal basis in each multiplicity space, the expectation has the form
\begin{equation}\label{eq:edge}
 \E_i(Z)=\sum_{e\in\out(i)}p_e V_e^*Z_{j(e)}V_e\,,
 \qquad p_e>0\,,\qquad \sum_{e\in\out(i)}p_e=1\,.
\end{equation}
Indeed, compression by the central unit of row~$i$ removes the other rows. On the block over~$(i,j)$, bimodularity gives the identity on~$B(K_i)$ tensored with a normal positive functional on the multiplicity algebra. Diagonalizing its density gives~\eqref{eq:edge}. Faithfulness excludes zero eigenvalues, and normality and unitality give the sum. We write~$i(e)$ and~$j(e)$ for the endpoints when these are not specified by the summation.

\subsection{The induced module}

For a normal left~$N$-module~$K$, put~$L=L^2(M)\otimes_N K$ and~$W\xi=\widehat{\one}\otimes\xi$. On elementary tensors the inner product, linear in its second variable, is
\begin{equation*}
 \langle\widehat x\otimes\xi,\widehat y\otimes\eta\rangle
 =\langle\xi,E_N(x^*y)\eta\rangle\qquad(x,y\in M)\,.
\end{equation*}
Write~$\End_N(K)$ for the algebra of bounded~$N$-linear operators. For a finite module, denote by~$\Tr_{N,K}$ the trace on this algebra that assigns to a projection the~$N$-dimension of its range. Here and below, finiteness of a module refers to its Murray--von Neumann dimension.

\begin{lem}\label{lem:ind}
The map~$W$ is an~$N$-linear isometry and~$\dim_M L=\dim_N K$. For finite~$K$ one has
\begin{equation}\label{eq:trace}
 \Tr_{N,K}(W^*TW)=\Tr_{M,L}(T)\qquad(T\in\End_M(L))\,.
\end{equation}
\end{lem}
\begin{proof}
Write~$K=bL^2(N)^k$ with~$b$ a projection over~$N^\op$, allowing an arbitrary cardinal~$k$. Coordinatewise left multiplication identifies~$L$ with~$bL^2(M)^k$. Before compression, the inner product above gives the isometry and the products~$x\widehat{\one}$ in individual coordinates give density. The identification respects the right action of~$N$, hence also the cut by~$b$. In this model~$W$ is inclusion. The dimension of either module is the matrix trace of~$b$ computed with~$\tau$.

For finite dimension one can take~$k$ finite by comparison of projections. The endomorphism algebras are then the corners by~$b$ of~$M_k(N^\op)$ and~$M_k(M^\op)$. Compressing a right multiplication by~$x$ to~$L^2(N)$ gives right multiplication by~$E_N(x)$, since~$E_N(yx)=yE_N(x)$ for~$y\in N$. This entrywise expectation respects~$b$ and preserves~$\Tr_k\otimes\tau$, which proves~\eqref{eq:trace}.
\end{proof}

\subsection{Nondegeneracy}

Use a finite right Pimsner--Popa frame~$u_1,\ldots,u_k$ for~$M$ over~$N$~\cite[\S 1]{PP}, \cite[\S 2.4]{Popa}. Thus
\begin{equation}\label{eq:frame}
 x=\sum_a u_a E_N(u_a^*x)\quad(x\in M)\,,
 \qquad \sum_a u_a u_a^*=\lambda\one\,.
\end{equation}
For each row let~$L_i=L^2(M)\otimes_N K_i$, and let~$S_i=\bigoplus_{e\in\out(i)}H_{j(e)}$. Repeated edges give separate summands. Define
\begin{equation}\label{eq:unitary}
 U_i:L_i\longrightarrow S_i\,,\qquad
 U_i(\widehat x\otimes\xi)=
 \big(\sqrt{p_e}\,x_{j(e)}V_e\xi\big)_{e\in\out(i)}\,,
\end{equation}
where~$x_j$ denotes the action of~$x$ on~$H_j$. The commuting square identity applied to~$x^*y$ says exactly that~$U_i$ is an isometry. It is~$M$-linear. Conversely, given compatible actions and~\eqref{eq:edge}, isometry of these maps implies~$\E|_M=E_N$ by taking~$x=\one$ in the inner product.

\begin{prop}\label{prop:edge}
The square is nondegenerate if and only if every~$U_i$ is unitary. Equivalently, the same frame reconstructs the entire atomic algebra,
\begin{equation}\label{eq:fullframe}
 Z=\sum_a u_a\E(u_a^*Z)\qquad(Z\in\M)\,.
\end{equation}
\end{prop}
\begin{proof}
Let~$D_i=U_iW_i$, where~$W_i$ is the inclusion of Lemma~\ref{lem:ind}. The range of~$U_i$ is the closed span of~$MD_iK_i$. The coordinate action of~$\M$ on~$S_i$ is normal, and~$\N D_iK_i\subset D_iK_i$. Under nondegeneracy, any vector orthogonal to the range is therefore orthogonal to~$\M D_iK_i$, by applying the corresponding vector functionals to~$M\N$. Fix a unit vector~$\xi\in K_i$. A rank-one operator in column~$j$ can send~$\sqrt{p_e}V_e\xi$ to any prescribed vector of~$H_j$ while killing the other vectors of that column in~$D_i\xi$. This gives every single-coordinate vector and proves surjectivity.

For the converse let~$T_a\xi=\widehat u_a\otimes\xi$ in~$L_i$. Equation~\eqref{eq:frame} gives~$\sum_aT_aT_a^*=I_{L_i}$ on elementary tensors. Conjugate by~$U_i$ and take the block from edge~$f$ to edge~$e$, with~$j=j(e)$ and~$l=j(f)$. Unitarity gives
\begin{equation}\label{eq:blocks}
 \sqrt{p_ep_f}\sum_a (u_a)_j V_eV_f^*(u_a)_l^*
 =\begin{cases}I_{H_j}&e=f\,,\\0&e\ne f\,.\end{cases}
\end{equation}
Apply the right side of~\eqref{eq:fullframe} in column~$j$ to~$V_e\xi$. Expanding~\eqref{eq:edge} gives a sum over~$f\in\out(i)$ in which~\eqref{eq:blocks} kills every term except~$Z_jV_e\xi$. The vectors so obtained test every incoming summand. Finally, \eqref{eq:fullframe} gives even the algebraic span condition.
\end{proof}

\subsection{The trace of one edge}

\begin{prop}\label{prop:deficit}
Suppose the couplings are finite. Write~$P_e$ for the projection onto the copy of~$H_j$ indexed by~$e:i\to j$ in~$S_i$, and put~$Q_i=U_iU_i^*$. Then
\begin{equation}\label{eq:deficit}
 t_j-s_i p_e=\Tr_{M,H_j}\big(P_e(1-Q_i)P_e|_{H_j}\big)\ge0\,.
\end{equation}
In particular, nondegeneracy is equivalent to~$Gt=s$.
\end{prop}
\begin{proof}
The identity~$W_i^*U_i^*P_eU_iW_i=p_e I_{K_i}$ and~\eqref{eq:trace} give
\begin{equation*}
 s_i p_e=\Tr_{M,L_i}(U_i^*P_eU_i)
        =\Tr_{M,H_j}(P_eQ_iP_e|_{H_j})\,.
\end{equation*}
For the last equality place~$P_eU_i:L_i\to H_j$ in an off-diagonal corner of~$\End_M(L_i\oplus H_j)$ and take the trace of its two products with its adjoint. This proves~\eqref{eq:deficit}. If~$Gt=s$, the nonnegative deficits at each row sum to zero. Faithfulness gives~$(1-Q_i)P_e=0$ for every~$e$, hence~$Q_i=1$. Conversely, unitarity makes all deficits zero, so summation gives~$Gt=s$.
\end{proof}

\begin{proof}[Proof of Theorem A]
For a nondegenerate square, induction on each row and restriction of each column give
\begin{equation}\label{eq:dims}
 Gt=s\,,\qquad G^{\mathsf T}s=\lambda t\,.
\end{equation}
These are entrywise sums over edges, also valid with infinite entries. For the second use~$\dim_N H_j=\lambda\dim_M H_j$, first on~$L^2(M)$ and then on direct sums and their module summands~\cite[\S 3.4]{Popa}. Thus finiteness propagates along every edge.

For finite couplings, Proposition~\ref{prop:deficit} gives~$s_i p_e=t_j$ on each edge. Every eigenvalue of the multiplicity density over~$(i,j)$ is therefore~$t_j/s_i$. Moreover, for~$Z\ge0$,
\begin{equation*}
 T_s(\E Z)
 =\sum_{e:i\to j}s_i p_e\Tr_{K_i}(V_e^*Z_jV_e)
 =\sum_j t_j\Tr_{H_j}(Z_j)=T_t(Z)\,.
\end{equation*}
All sums here are of nonnegative terms and the incoming copies exhaust each column. Taking~$Z\in\N_+$ proves the restriction formula as well.
\end{proof}

Even for a degenerate square the deficits have a trace interpretation. Put~$R_e=V_eV_e^*$ in column~$j(e)$, extended by zero elsewhere. The projections~$R_e$ are orthogonal, sum strongly to~$\one$ and commute with~$\N$. At finite couplings the operator~$B=\sum_{e:i\to j}(s_ip_e/t_j)R_e$ is a positive contraction and
\begin{equation*}
 T_s(\E Z)=T_t(B^{1/2}ZB^{1/2})\le T_t(Z)\qquad(Z\in\M_+)\,.
\end{equation*}
Equality for every~$Z$ forces~$B=\one$ by testing rank-one projections under each~$R_e$. Thus equality characterizes nondegeneracy.

\section{Central states and the graph norm}\label{sec:central}

From now on the square is nondegenerate. The frame in~\eqref{eq:frame} gives a normal unital completely positive map
\begin{equation*}
 \Phi(X)=\lambda^{-1}\sum_a u_aXu_a^*\qquad(X\in\M)\,.
\end{equation*}
We use it to compare the two ways of averaging an edge observable. Let~$z_i$ and~$w_j$ be the units of the row and column blocks, and set~$\A=\N'\cap\M$.

\begin{lem}\label{lem:two}
For~$e:i\to j$ one has
\begin{equation}\label{eq:two}
 \E(R_e)=p_e z_i\,,\qquad
 \Phi(R_e)=q_e w_j\,,\qquad q_e=\frac1{\lambda p_e}\,.
\end{equation}
The~$q_e$ sum to one at every column. Both maps vanish on~$V_eV_f^*$ for distinct parallel edges. Every row and column has degree at most~$\lambda$, counting multiplicity.
\end{lem}
\begin{proof}
Apply~\eqref{eq:edge} and~\eqref{eq:blocks}. Sum the second identity in~\eqref{eq:two} over~$\inc(j)$ and use normality and~$\Phi(w_j)=w_j$. Since both probabilities are at most one, each is at least~$1/\lambda$.
\end{proof}

The algebra~$\A$ is the product of the multiplicity matrix algebras. Thus~$\E$ and~$\Phi$ on~$\A$ see only the diagonal entries in our chosen bases. Write~$\delta=\sqrt\lambda$. For finitely supported vectors~$u,v$,
\begin{equation}\label{eq:norm}
 |\langle u,Gv\rangle|
 \le\delta\sum_{e:i\to j}\sqrt{p_eq_e}\,|u_i v_j|
 \le\delta\|u\|_2\|v\|_2\,,
\end{equation}
by the two stochasticity identities. In particular~$\rho=\|G\|/\delta$ belongs to~$(0,1]$.

\subsection{Averaging a central state}

Recall that extremality means that the normalized trace on~$\End_N(L^2(M))$ agrees with~$\tau$ on~$N'\cap M$ acting by left multiplication~\cite[\S 2.2]{Popa}. This holds in particular when~$N'\cap M=\C\one$.

\begin{lem}\label{lem:central}
Suppose~$N\subset M$ is extremal. If~$\varphi$ is an~$M$-central state on a $C^*$-algebra containing~$M$ unitally, then~$\varphi(\Phi(X))=\varphi(X)$ for every~$X$ in that algebra commuting with~$N$, where~$\Phi$ is given by the same finite sum.
\end{lem}
\begin{proof}
The restriction of~$\varphi$ to~$M$ is~$\tau$. Indeed, comparison of projections with sums of equivalent projections of trace~$1/n$ determines any tracial state on projections, and finite-spectrum approximation determines it on~$M$. For the polar decomposition~$x=v|x|$ in~$M$, centrality gives
\begin{equation*}
 |\varphi(Xx)|=|\varphi(|x|^{1/2}Xv|x|^{1/2})|\le\|X\|\tau(|x|)\,.
\end{equation*}
By~$L^1(M,\tau)^*=M$ there is~$a\in M$ with~$\varphi(Xx)=\tau(ax)$ for all~$x\in M$. Since~$X$ commutes with~$N$ and~$\varphi$ is~$M$-central, the functional in~$x$ is~$N$-central. Thus~$a\in N'\cap M$.

Let~$e_N$ be the Jones projection onto~$L^2(N)$ and~$M_1=\langle M,e_N\rangle$ the basic construction. Right multiplication by~$a$ on~$L^2(M)$ satisfies
\begin{equation*}
 R(a)=\sum_b u_b a e_Nu_b^*\,,
\end{equation*}
as follows from~\eqref{eq:frame} and~$a\in N'$. Write~$\tau'$ for the normalized trace on~$\End_N(L^2(M))$ restricted to~$N'\cap M$ acting on the left. Modular conjugation takes~$M_1$ onto this endomorphism algebra and~$R(a)$ to left multiplication by~$a^*$. Hence~$\tau_{M_1}(R(a))=\overline{\tau'(a^*)}=\tau(a)$ by extremality. The basic construction trace formula now yields
\begin{equation*}
 \varphi(\Phi(X))=\lambda^{-1}\sum_b\tau(a u_b^*u_b)
 =\tau_{M_1}(R(a))=\tau(a)=\varphi(X)\,.
\end{equation*}
Only the restriction of~$\varphi$ to~$M$ was required to be normal.
\end{proof}

\subsection{An exact formula on the relative commutant}

For a finitely supported probability~$\mu$ on the columns, first move to a row using~$q$, then choose an edge from that row using~$p$. The two successive edges have laws~$b$ and~$a$ given by
\begin{equation}\label{eq:laws}
 b_e=\mu_j q_e\,,\qquad
 \nu_i=\sum_{f\in\out(i)}b_f\,,\qquad
 a_e=\nu_i p_e\qquad(e:i\to j)\,.
\end{equation}
We keep track of individual edges even if their endpoints agree. Define
\begin{equation}\label{eq:gamma}
 \Gamma=\inf_{\mu}\sum_e|a_e-b_e|\,,
\end{equation}
where the infimum is over these finite probabilities. On a disjoint union~$\Gamma$ is the infimum of its component values, by splitting~$\mu$ into its normalized restrictions.

\begin{thm}\label{prop:separate}
There is a self-adjoint contraction~$D\in\A$ with
\begin{equation}\label{eq:witness}
 \Phi(\E D-D)\ge\Gamma\one\,.
\end{equation}
No larger constant works in~\eqref{eq:witness} for such a contraction. Moreover,
\begin{equation}\label{eq:bounds}
 2(1-\rho)\le\Gamma\le 2\sqrt{1-\rho^2}\,.
\end{equation}
If the inclusion is extremal and the set~$\mathcal S_M$ of~$M$-central states on~$\M$ is nonempty, then
\begin{equation}\label{eq:restricted}
 \Gamma=\min_{\varphi\in\mathcal S_M}
 \big\|(\varphi\circ\E-\varphi)|_{\A}\big\|\,.
\end{equation}
Under these hypotheses the same~$D$ satisfies~$(\varphi\circ\E-\varphi)(D)\ge\Gamma$ for every~$\varphi\in\mathcal S_M$.
\end{thm}

\begin{proof}
\textit{A simultaneous test.}
By Lemma~\ref{lem:two}, replacing a self-adjoint contraction in~$\A$ by its diagonal~$D_\theta=\sum_e\theta_eR_e$, $|\theta_e|\le1$, preserves both~$\E D$ and~$\Phi(D)$. The column values of~$\Phi(\E D_\theta-D_\theta)$ are
\begin{equation}\label{eq:column}
 L_j(\theta)=\sum_{e\in\inc(j)}q_e
 \left(\sum_{f\in\out(i(e))}p_f\theta_f-\theta_e\right).
\end{equation}
Consequently~$\sum_j\mu_jL_j(\theta)=\sum_e(a_e-b_e)\theta_e$. Its maximum over the cube is~$\|a-b\|_1$, proving the upper limit on the constant in~\eqref{eq:witness}.

For any nonempty finite set of columns, the attainable vectors of column values form a compact convex set. If this set missed the orthant with every coordinate at least~$\Gamma$, strict separation would give a nonnegative linear functional, normalized to a probability~$\mu$ on those columns, with~$\max_\theta\sum_j\mu_jL_j(\theta)<\Gamma$. This contradicts~\eqref{eq:gamma}. Each column depends on finitely many edges, so compactness of the product cube gives one~$\theta$ satisfying all the inequalities.

\textit{Comparison with the graph norm.}
The overlap of the two laws satisfies
\begin{equation*}
 \sum_e\min(a_e,b_e)\le\sum_e\sqrt{a_eb_e}
 =\delta^{-1}\langle\sqrt\nu,G\sqrt\mu\rangle\le\rho\,.
\end{equation*}
Since both laws have mass one, this proves the lower bound. For the reverse estimate, in each row with~$\nu_i>0$ let~$r_e=b_e/\nu_i$ and set
\begin{equation*}
 F_i=\sum_{e\in\out(i)}\sqrt{p_e r_e}
    =\frac{(G\sqrt\mu)_i}{\delta\sqrt{\nu_i}}\,.
\end{equation*}
Factoring~$p_e-r_e$ as a difference of squares and using Cauchy--Schwarz gives~$\sum_{e\in\out(i)}|p_e-r_e|\le2\sqrt{1-F_i^2}$. Averaging over rows and using concavity gives
\begin{equation*}
 \|a-b\|_1\le 2\sum_{\nu_i>0}\nu_i\sqrt{1-F_i^2}
 \le 2\sqrt{1-\|G\sqrt\mu\|_2^2/\lambda}\,.
\end{equation*}
Rows of zero mass contribute zero to~$G\sqrt\mu$. Nonnegative finitely supported unit vectors suffice to compute~$\|G\|$, since~$G$ has nonnegative entries. Taking the infimum proves~\eqref{eq:bounds}.

\textit{Central states.}
For an extremal inclusion, apply Lemma~\ref{lem:central} to~$\E D-D$ in~\eqref{eq:witness}. This proves the simultaneous bound without evaluating a singular state term by term.

Conversely, fix~$\psi\in\mathcal S_M$. Each column admits an~$M$-central state~$\psi_j$ on~$B(H_j)$. Indeed, every~$H_l$ embeds~$M$-linearly into an amplification of~$H_j$, since a nonzero projection over the factor~$M^\op$ has full central support. With such isometries~$V_l:H_l\to H_j\otimes\ell^2(I_l)$, compose~$\psi$ with the unital~$M$-bimodular map~$X\mapsto(V_l^*(X\otimes I)V_l)_l$. For finite~$\mu$ use~$\varphi_\mu(Z)=\sum_j\mu_j\psi_j(Z_j)$. By Lemma~\ref{lem:central}, its defect on any self-adjoint contraction in~$\A$ is~$\sum_j\mu_jL_j(\theta)$ for the corresponding diagonal entries. Its restricted norm is exactly~$\|a-b\|_1$. This proves equality of the infima. Weak-star compactness of~$\mathcal S_M$ and lower semicontinuity of the restricted norm give the minimum.
\end{proof}

Thus~$\Gamma=0$ is equivalent to~$\|G\|^2=\lambda$. For an extremal inclusion the existence of a hypertrace forces this equality even when~$\E$ preserves no faithful normal semifinite trace. At equality, \eqref{eq:restricted} only controls the restriction to~$\A$.

\section{Graphs at indices just above four}\label{sec:graphs}

The numbers~$p_e,q_e$ define a walk~$P$ on the bipartite graph, moving from rows to columns with~$p$ and back with~$q$. The product of the transition probabilities in opposite directions is always~$1/\lambda$. This local equation restricts both the lengths of finite arms and the number of infinite directions at a vertex.

\subsection{Arms and exceptional indices}

For~$x>4$ define
\begin{equation}\label{eq:rec}
 a_0(x)=0\,,\qquad a_{n+1}(x)=\frac1{x(1-a_n(x))}\,,\qquad
 t(x)=\frac{1-\sqrt{1-4/x}}2\,.
\end{equation}
The sequence increases strictly to the smaller fixed point~$t(x)$. For~$n\ge1$, both~$a_n(x)$ and~$t(x)$ decrease strictly with~$x$. Define~$\lambda_\infty$ and~$\lambda_n$ for~$n\ge6$ by
\begin{align}
 a_1(\lambda_\infty)+a_2(\lambda_\infty)+t(\lambda_\infty)&=1\,,\label{eq:limit}\\
 a_1(\lambda_n)+a_2(\lambda_n)+a_n(\lambda_n)&=1\,.\label{eq:exceptions}
\end{align}
Indeed, $a_n(4)=n/(2n+2)$ by continuous extension, so the left sides as functions of the argument exceed one at four and tend to zero at infinity. Monotonicity gives~$\lambda_n\uparrow\lambda_\infty$ strictly. To see convergence, for every~$4<x<\lambda_\infty$ the sum with~$a_n(x)$ exceeds one for all sufficiently large~$n$. Substitution gives
\begin{equation*}
 \lambda_\infty^3-5\lambda_\infty^2+4\lambda_\infty-1=0\,,
 \qquad \lambda_6(\lambda_6-1)^2(\lambda_6-3)(\lambda_6-4)=1\,.
\end{equation*}
In particular~$\lambda_6=\lambda_*$ is the first squared bipartite graph norm above four~\cite[Theorem 2.5]{BN}. We give a direct argument for the graph restrictions needed here, including the possible finite components beyond this first value.

Write~$T_{l,m,n}$ for the tree with three arms of lengths~$l,m,n$ measured in edges. In what follows~$t=t(\lambda)$ and~$a_n=a_n(\lambda)$, and~$\alpha>0$ is determined by~$\delta=2\cosh\alpha$. Thus~$1-2t=\tanh\alpha$. The role of~$\lambda_\infty$ is that
\begin{equation*}
 a_1+a_2+t>1\qquad(4<\lambda<\lambda_\infty)\,.
\end{equation*}
This rules out a vertex with three disjoint arms of lengths one, two and infinity. The propagation of these bounds also rules out two distinct branch points.

\begin{prop}\label{prop:trees}
Suppose~$4<\lambda<\lambda_\infty$. Each component is either
\begin{itemize}
\item an even cycle (including a double edge), a ray~$A_\infty$, a line~$A_{\infty,\infty}$ or a fork~$D_\infty$ with two short leaves at the end of a ray, all of norm two, or
\item a finite tree of norm~$\delta$, of shape~$T_{1,2,n}$ at~$\lambda=\lambda_n$ or~$T_{1,3,4}$ at~$\lambda=\lambda_9$.
\end{itemize}
\end{prop}
\begin{proof}
On a tree, start with a positive weight at one vertex and propagate it by
\begin{equation}\label{eq:pr}
 p_e=\frac{h_j}{\delta h_i}\,,\qquad q_e=\frac{h_i}{\delta h_j}
 \qquad(e:i\to j)\,.
\end{equation}
This is consistent because~$p_eq_e=\delta^{-2}$. Stochasticity gives~$Ah=\delta h$ for the adjacency operator~$A$. Hence a finite tree has norm~$\delta$ by Perron--Frobenius. In particular a finite path is impossible.

A direction admitting a nonbacktracking walk of length~$k$ has initial probability at least~$a_k$. For~$k=1$ this is Lemma~\ref{lem:two}. If the next forward probability is at least~$a_{k-1}$, the backward probability is at most~$1-a_{k-1}$, proving the induction. Equality holds for a simple arm of length~$k$ ending at a leaf with no intermediate branching. An indefinitely continuable direction therefore has probability at least~$t$. A direction leading to another branch vertex has probability strictly greater than~$t$. Indeed the last step into that vertex has probability at least~$1/(\lambda-2)>t$, and the increasing recursion in~\eqref{eq:rec} preserves the strict inequality on working backwards.

Since~$t+a_1+a_2>1$, a vertex of degree at least three with one direction of probability at least~$t$ has exactly two other directions, both ending immediately at leaves. Indeed, three other edges would require probability at least~$3a_1>a_1+a_2$. It follows that a cycle admits no attachments, and a tree with two branch vertices could only be a finite path with two leaves attached at each end. That tree has norm two, with eigenvector one along the path and~$1/2$ on the leaves. In an infinite tree a branch vertex has an infinite direction by local finiteness, so only~$D_\infty$ occurs with branching.

It remains to examine a finite tree with one branch vertex. Its outgoing probabilities are exactly the~$a_k$ for its arm lengths. As~$\lambda<102/25$, direct substitution at~$102/25$ gives
\begin{equation}\label{eq:armchecks}
 3a_1+a_2>1\,,\quad 2a_2+a_3>1\,,\quad
 a_1+2a_4>1\,,\quad a_1+a_3+a_5>1\,.
\end{equation}
Degree greater than four is impossible, and four leaves give~$4/\lambda<1$. The first inequality in~\eqref{eq:armchecks} rules out all other degree-four cases. Order the three remaining lengths as~$l\le m\le n$. The last three inequalities, together with~$a_l+a_m+a_n=1$, leave only~$(1,2,n)$ with~$n\ge6$ and~$(1,3,4)$. Indeed~$(2,2,2)$, $(1,3,3)$, $(1,2,5)$ and~$(1,1,n)$ already give sums at most one at~$x=4$. For~$(1,3,4)$, the identity
\begin{equation*}
 a_1+a_2+a_9-1
 =\frac{(\lambda-2)(\lambda^2-4\lambda+2)}
 {(\lambda-1)(\lambda^2-5\lambda+5)}(a_1+a_3+a_4-1)
\end{equation*}
follows by substitution from~\eqref{eq:rec}. The multiplier is positive, so the two equations have the same root.

Cycles have norm two, as do the ray and line by the degree bound and arbitrarily long paths. The fork also contains such paths. It admits a positive eigenfunction at two with weights one on the ray and~$1/2$ on its leaves, so the weighted Schur test gives the reverse inequality.
\end{proof}

The transition equations allow the listed finite trees. Their realization for a given inclusion is a further constraint on projections in the algebras of Section~\ref{sec:build}.

\subsection{Weights and traces}

On every tree, \eqref{eq:pr} makes~$\pi_x=h_x^2$ a reversible measure. It also gives an invariant semifinite trace with column weights~$h_j$ and row weights~$\delta h_i$, by the trace computation of Theorem~A. At finite couplings one can take~$h_i=s_i/\delta$ and~$h_j=t_j$.

More generally, for any faithful normal expectation on an atomic inclusion with a simple tree as graph, propagate the trace equation~$t'_j=p_e s'_i$ from one positive finite weight. There is no consistency constraint around a loop, and row stochasticity gives~$\sum_{e\in\out(i)}t'_{j(e)}=s'_i$. In particular a bilateral line is tracial in the sense of~\cite[\S 3.3]{Popa}. This bears on the description in~\cite[Proposition 3.9.2(2)]{Popa}. If the graph there is the simple bilateral line, its atomic expectation preserves a normal semifinite faithful trace. Failure to preserve a finite trace on an intermediate factor would not exclude this possibility, since the atomic trace can be infinite on every nonzero projection of that factor.

On the infinite trees, the recurrence~$h_{n-1}+h_{n+1}=\delta h_n$ gives the following complete list up to scale.
\begin{itemize}
\item On the ray, number the endpoint~$0$. The condition~$h_{-1}=0$ gives~$h_n=\sinh((n+1)\alpha)$.
\item On the line, $h_n=a e^{n\alpha}+b e^{-n\alpha}$ for~$n\in\mathbb Z$. Positivity at both ends is equivalent to~$a,b\ge0$ and~$a+b>0$.
\item On the fork, number the branch vertex~$0$ and the long arm~$1,2,\ldots$. Each short leaf has weight~$h_0/\delta$, so~$h_1=(\delta-2/\delta)h_0$. Thus~$h_n=\cosh((n+1)\alpha)$ for~$n\ge0$, with weight~$1/2$ on each short leaf.
\end{itemize}
Multiplication by~$h$ conjugates~$P$ on~$\ell^2(\pi)$ to~$A/\delta$ on ordinary~$\ell^2$. On these trees the one-step norm is~$2/\delta$ and the two-step norm on each color is~$4/\lambda$, since the two diagonal blocks of~$A^2$ are~$GG^*$ and~$G^*G$. Along each end the directional probabilities tend, in some order, to~$t$ and~$1-t$. At~$\lambda=401/100$ they tend to~$(1\pm1/\sqrt{401})/2$, and the two-step norm is~$1-1/401$.

On a cycle, successive forward probabilities satisfy
\begin{equation}\label{eq:forward}
 r_{k+1}=F(r_k)\,,\qquad F(r)=1-\frac1{\lambda r}\,.
\end{equation}
The map is strictly increasing, so a periodic orbit is constant. Orient the cycle to have forward probability~$1-t$. An invariant normal semifinite faithful trace would assign positive finite weights to rank-one projections in every block. Testing on each edge forces~$t'_j=p_es'_i$, hence~\eqref{eq:pr} with~$h_i=s'_i/\delta$ and~$h_j=t'_j$. This would give a positive eigenvector at~$\delta>2$ on a cycle. Consequently every cycle is nontracial and all its couplings are infinite by Theorem~A and~\eqref{eq:dims}.

\section{Sharp bounds from intervals}\label{sec:bounds}

On the line a step from one column to the next passes through a row. Measuring the defect after this intermediate average allows cancellation at the row. As a result, the relevant spacing in the exponential weights is~$2\alpha$.

For~$\eta>0$ set
\begin{equation}\label{eq:cm}
 c_m(\eta)=
 \frac{\cosh(m\eta)/\cosh\eta+1}{\sinh(m\eta)/\sinh\eta+m}\,,
 \qquad c(\eta)=\inf_{m\in\mathbb Z_{\ge1}}c_m(\eta)\,.
\end{equation}
Since~$c_m(\eta)\to\tanh\eta$, one has~$0<c(\eta)\le\tanh\eta$.

\begin{lem}\label{lem:boundary}
Let~$y_n=A_0e^{n\eta}+B_0e^{-n\eta}$ be positive on the integers or on a ray of integers extending to the right. At a missing left neighbor of a ray assume that the extrapolated value is nonpositive. For every interval~$S$ of~$m$ vertices,
\begin{equation}\label{eq:interval}
 \frac{\sum_{\{j,k\}\in\partial S}y_j y_k}{2\cosh\eta\sum_{j\in S}y_j^2}
 \ge c_m(\eta)\,,
\end{equation}
where~$\partial S$ consists of edges with precisely one endpoint in~$S$. Equality holds on the line for weights symmetric about the midpoint of~$S$.
\end{lem}
\begin{proof}
Translate the midpoint to zero, allowing half-integer coordinates, and write~$y_q=ae^{q\eta}+be^{-q\eta}$. Set~$z=2ab/(a^2+b^2)\le1$. Include the extrapolated boundary term if necessary, which can only decrease the numerator. Geometric summation gives
\begin{align*}
 \sum_{q\in S}y_q^2
 &=(a^2+b^2)\left(\frac{\sinh(m\eta)}{\sinh\eta}+mz\right),\\
 \frac{y_{-(m+1)/2}y_{-(m-1)/2}+y_{(m-1)/2}y_{(m+1)/2}}{2\cosh\eta}
 &=(a^2+b^2)\left(\frac{\cosh(m\eta)}{\cosh\eta}+z\right).
\end{align*}
The ratio of the second quantity to the first is nonincreasing in~$z$ wherever the denominator is positive, since~$\tanh(m\eta)\le m\tanh\eta$ by concavity. At~$z=1$ it is~$c_m(\eta)$.
\end{proof}

For comparison, consider all positive profiles on the three infinite trees in Proposition~\ref{prop:trees}. The sharp uniform lower bound for the one-step boundary ratio
\begin{equation*}
 \frac{\sum_{\{x,y\}\in\partial S}h_x h_y}{\delta\sum_{x\in S}h_x^2}
\end{equation*}
over nonempty finite sets is~$c(\alpha)$. It suffices to treat connected sets, by additivity. Lemma~\ref{lem:boundary} covers paths on the ray and line and intervals in the long arm of the fork. A short leaf alone has ratio one. A set containing the branch vertex can only decrease its ratio by adjoining both short leaves. For the resulting set with vertices~$0,\ldots,n$ and both leaves, numerator and denominator are each half the corresponding quantity for~$[-n-1,n+1]$ on the line~$h_k=\cosh(k\alpha)$. Centered intervals on suitable lines give sharpness.

There is a direct interpretation of the one-step bound. On such a tree, the largest~$c$ for which some contraction~$D_\theta$ satisfies both
\begin{equation*}
 \E D_\theta\ge c\one\qquad\text{and}\qquad \Phi(D_\theta)\le-c\one
\end{equation*}
is the infimum of the one-step boundary ratios for that tree. Indeed, apply the separation argument of Theorem~\ref{prop:separate} to the row and negated column averages together. Write the nonnegative multipliers as~$h_x^2 f_x$ with~$f$ finitely supported. By~\eqref{eq:pr} the maximum pairing over~$|\theta_e|\le1$ is
\begin{equation*}
 \frac1\delta\sum_{e:i\to j}h_i h_j|f_i-f_j|\,.
\end{equation*}
It must be at least~$c\sum_x h_x^2 f_x$. Testing indicators gives necessity, and integrating the inequalities for~$\{x:f_x>u\}$ over~$u>0$ gives sufficiency. This argument gives~$\Gamma\ge2c(\alpha)$. To obtain the sharp bound we can impose a single inequality per column as in~\eqref{eq:column}.

\subsection{The two-step boundary}

\begin{thm}\label{thm:twostep}
Suppose~$\lambda>4$ and all components are cycles or one of the three infinite trees of Proposition~\ref{prop:trees}. Then
\begin{equation}\label{eq:sharp}
 \Gamma\ge L(\lambda):=\frac{2(\lambda-2)}{\lambda}\,c(2\alpha)\,.
\end{equation}
The bound is sharp over these weighted graphs. On every cycle~$\Gamma=2\tanh\alpha$.
\end{thm}
\begin{proof}
\textit{Lines and rays.}
Number the columns consecutively, with weights~$y_j$, and set~$d_j=\mu_j/y_j^2$. Each intervening row joins two consecutive columns. A leaf row contributes zero to~\eqref{eq:gamma}. At a row~$i$ between~$j$ and~$k$ with outgoing probabilities~$p_j,p_k$, the incoming masses are~$h_i^2p_jd_j$ and~$h_i^2p_kd_k$ by reversibility. Redistributing them contributes
\begin{equation*}
 2h_i^2 p_jp_k |d_j-d_k|
 =\frac{2}{\lambda}y_j y_k|d_j-d_k|
\end{equation*}
to the sum of absolute differences. Integrating the boundaries of~$\{j:d_j>u\}$ over~$u>0$, and using~$\sum y_j^2d_j=1$, now gives
\begin{equation}\label{eq:coarea}
 \Gamma=\frac{2}{\lambda}
 \inf_{S}\frac{\sum_{\{j,k\}\in\partial S}y_j y_k}{\sum_{j\in S}y_j^2}\,,
\end{equation}
where~$S$ ranges over nonempty finite intervals of columns. Each level set splits into intervals, and normalized indicators~$d=\one_S/\sum_{j\in S}y_j^2$ give the reverse bound.

The column spacing is~$\eta=2\alpha$. On a ray the missing predecessor has extrapolated value~$-\sinh\alpha$ or zero according to the endpoint color. Since~$2\cosh(2\alpha)=\lambda-2$, Lemma~\ref{lem:boundary} gives~\eqref{eq:sharp}. Centering a hyperbolic cosine on~$m$ consecutive columns gives equality in~\eqref{eq:interval} for each~$m$, proving sharpness over lines.

\textit{The fork.}
Use the line with~$h_n=\cosh(n\alpha)$ and give vertex~$1$ the color of the desired branch vertex. Choose edge coefficients satisfying~$L_j(\theta)\ge L(\lambda)$ on this line, by Theorem~\ref{prop:separate}. Average them with their reflection about zero. The inequalities are linear and reflection preserves the walk and the coloring.

Identify~$n$ and~$-n$ for~$n\ge1$ and replace vertex~$0$ by two leaves of weight~$1/2$ attached to vertex~$1$. Give both new edges the value of the original edge~$\{0,1\}$. At~$1$ the probabilities of the two leaf edges add to the old probability of moving to~$0$. At either leaf the step is deterministic and gives the old average at~$0$ by symmetry. Thus both successive averages in~\eqref{eq:column} are unchanged, for either coloring. This proves the bound on the fork.

\textit{Cycles.}
Set~$\theta_e=1$ if traversal in the more probable direction goes from row to column and~$\theta_e=-1$ otherwise. The row average is~$1-2t$ and the column average is~$2t-1$, giving~$L_j(\theta)=2\tanh\alpha$. This attains the upper bound in~\eqref{eq:bounds}, since~$\|G\|=2$. Finally~$(\lambda-2)\tanh(2\alpha)/\lambda=\tanh\alpha$, so~\eqref{eq:sharp} follows.
\end{proof}

\subsection{Evaluation of the constant}

\begin{lem}\label{lem:number}
The infimum in~\eqref{eq:cm} is attained. As~$\lambda\downarrow4$,
\begin{equation}\label{eq:asym}
 L(\lambda)\sim\frac{2}{x_0}\sqrt{\lambda-4}\,,
 \qquad x_0\tanh(x_0/2)=2\,,\quad x_0>0\,.
\end{equation}
At~$\lambda=401/100$ the unique minimizer for~$c(2\alpha)$ is~$24$ and~$0.08327284<L(\lambda)<0.08327285$.
\end{lem}
\begin{proof}
Put~$C=\cosh\eta$ and~$d=\sinh\eta/\eta$. At~$x=m\eta$ the ratio~$c_m(\eta)$ equals~$\tanh\eta$ times
\begin{equation*}
 f_\eta(x)=\frac{\cosh x+C}{\sinh x+dx}\,.
\end{equation*}
The derivative has the sign of
\begin{equation*}
 dx\tanh x-(C+d)-(1+Cd)\sech x\,,
\end{equation*}
which increases strictly from a negative value to infinity. Thus the sequence decreases and then increases, with a possible tie at the minimum.

For~$\eta=2\alpha$ and~$\lambda=401/100$, $C=201/200$. Start~$X_0=1$, $X_1=C$, $Y_0=0$, $Y_1=1$ and use~$Z_{m+1}=2CZ_m-Z_{m-1}$ for both sequences. Then~$X_m=\cosh(m\eta)$ and~$Y_m=\sinh(m\eta)/\sinh\eta$. The rational numbers~$L_m=4(X_m+C)/(\lambda(Y_m+m))$ satisfy
\begin{equation*}
 \begin{array}{c|cc}
 m&\text{lower bound for }10^8 L_m&\text{upper bound for }10^8 L_m\\ \hline
 23&8\,334\,418&8\,334\,419\\
 24&8\,327\,284&8\,327\,285\\
 25&8\,332\,914&8\,332\,915
 \end{array}
\end{equation*}
by the recurrence and integer cross multiplication. The derivative test proves the assertion. For comparison, the one-step test gives~$2c(\alpha)=2c_{48}(\alpha)$ between~$0.08325695$ and~$0.08325696$. Indeed, the same recurrence with~$C=\sqrt{401}/20$ gives~$c_m(\alpha)=(X_m+C)/(C(Y_m+m))$. For~$m=47,48,49$ the integer parts of~$10^8\cdot 2c_m(\alpha)$ are respectively~$8327395$, $8325695$ and~$8327173$, by squaring the positive quantities in comparisons with~$\sqrt{401}$.

As~$\eta\downarrow0$ the zero of the derivative sign expression tends to the unique positive solution of~$x\sinh x=2(\cosh x+1)$, by strict monotonicity and convergence on compact intervals. A minimizing grid point is within~$\eta$ of that zero for small~$\eta$. Hence~$c(\eta)/\eta\to(\cosh x_0+1)/(\sinh x_0+x_0)=2/x_0$. Now~$2\alpha\sim\sqrt{\lambda-4}$, proving~\eqref{eq:asym}.
\end{proof}

\begin{proof}[Proof of Theorem C]
Apply Proposition~\ref{prop:trees} and Theorems~\ref{prop:separate} and~\ref{thm:twostep}. Lemma~\ref{lem:number} gives the numerical bound. The same conclusion holds at an exceptional index if the representation has no finite tree component. If such a component is present then~$\|G\|=\delta$, so~$\Gamma=0$ by~\eqref{eq:bounds}.
\end{proof}

For hyperfinite~$M$, the state space~$\mathcal S_M$ is nonempty, regardless of extremality. Indeed, extend~$\tau$ to a state on~$\M$. Average its conjugates over the unitary groups of an increasing net of finite-dimensional unital subalgebras with weakly dense union, using normalized Haar measure. A weak-star cluster point~$\psi$ still restricts to~$\tau$ and is central over the union. Cauchy--Schwarz gives~$|\psi([x,Z])|\le 2\|Z\|\|x\|_{2,\tau}$ for~$x\in M$ and~$Z\in\M$, so~$L^2$-density gives centrality over~$M$. The bound concerns the defect of those states. The existence of a hyperfinite subfactor at a prescribed index is a separate question.

\section{Extending a partition to a tree}\label{sec:build}

The row unitaries also give a construction in the opposite direction. A scalar partition at one vertex determines its adjacent modules. At each new vertex, keeping the unused space as a single summand continues the construction along a path.

\subsection{The two expectations}

For a nonzero finite~$N$-module~$K$ and a nonzero finite~$M$-module~$H$, use the two inclusions
\begin{equation}\label{eq:roots}
 \End_N(K)\subset\End_M(L^2(M)\otimes_N K)\,,\qquad
 C_H=\End_M(H)\subset D_H=\End_N(H)\,.
\end{equation}
The first embedding is~$Y\mapsto1\otimes Y$. The respective trace-preserving expectations, identifying the first range with~$\End_N(K)$, are
\begin{equation}\label{eq:rootexp}
 T\longmapsto W^*TW\,,\qquad
 X\longmapsto\Phi_H(X)=\lambda^{-1}\sum_a u_a X u_a^*\,.
\end{equation}
Both inclusions have index~$\lambda$ and are irreducible if~$N\subset M$ is irreducible.

For the compression formula, use the corner model of Lemma~\ref{lem:ind}. The first inclusion is a common corner of a matrix amplification of~$N^\op\subset M^\op$. For the second, first take~$H=L^2(M)$. Then~$C_H=JMJ$ and~$D_H=JM_1J$, where~$J\widehat x=\widehat{x^*}$. The map~$\Phi_H$ is~$C_H$-bimodular and sends~$e_N$ to~$\lambda^{-1}\one$ by~\eqref{eq:frame}. Thus it agrees with the conjugate of the dual expectation on the weakly dense span of~$C_H e_N C_H$, hence everywhere by normality. Amplification and compression by a projection over~$M^\op$ give the formula on general~$H$. Here we use the basic construction and common corner identities for the index~\cite[\S 0]{PP}, \cite[\S\S 2.1--2.2]{Popa}. The identity~$M'\cap M_1=J(N'\cap M)J$ gives irreducibility for the dual. Matrix units and comparison of projections give invariance under amplification and common nonzero corners.

At finite couplings the two expectations also detect failure of extremality. Here~$\tau'$ is the normalized trace on~$\End_N(L^2(M))$ restricted to left multiplication by~$N'\cap M$.

\begin{prop}\label{prop:discrepancy}
For every representation with finite couplings,
\begin{equation*}
 \Gamma\ge \|\tau|_{N'\cap M}-\tau'\|\,.
\end{equation*}
In particular, a finite tree component in such a representation forces the inclusion to be extremal.
\end{prop}
\begin{proof}
Fix a self-adjoint contraction~$x\in N'\cap M$, and let~$x_j$ denote its action on~$H_j$. Define real numbers of absolute value at most one by
\begin{equation*}
 \theta_e=s_i^{-1}\Tr_{N,K_i}(V_e^*x_jV_e)\qquad(e:i\to j)\,.
\end{equation*}
Their row averages are~$\sum_{e\in\out(i)}p_e\theta_e=\tau(x)$ by~\eqref{eq:edge}, since~$E_N(x)=\tau(x)\one$. On~$L^2(M)$ the second expectation in~\eqref{eq:rootexp} sends left multiplication by~$x$ to~$\tau'(x)\one$. Indeed its value is both a left multiplication and in~$M'$, and the expectation preserves the normalized trace. The same finite sum in~\eqref{eq:rootexp} therefore gives~$\Phi_{H_j}(x_j)=\tau'(x)I_{H_j}$ for every~$j$. By Theorem~A, $q_e=s_i/(\lambda t_j)$. Taking the normalized trace on~$D_{H_j}$ and summing over the incoming copies gives
\begin{equation*}
 \sum_{e\in\inc(j)}q_e\theta_e
 =\frac{\Tr_{N,H_j}(x_j)}{\lambda t_j}=\tau'(x)\,.
\end{equation*}
Consequently~$\sum_e(a_e-b_e)\theta_e=\tau(x)-\tau'(x)$ for every law in~\eqref{eq:laws}. Taking the infimum of~$\|a-b\|_1$ and then the supremum over~$x$ proves the bound. A finite tree component has norm~$\delta$ by~\eqref{eq:pr}, so~\eqref{eq:bounds} gives~$\Gamma=0$.
\end{proof}

\subsection{Construction from either color}

A scalar partition for an expectation is a finite family of nonzero orthogonal projections summing to the identity, each with scalar expectation. We call these scalars its probabilities.

\begin{prop}\label{prop:grow}
A scalar partition for either expectation in~\eqref{eq:rootexp} extends to a connected finite-coupling representation on a rooted tree. The root is the specified row~$K$ or column~$H$, with the given partition and probabilities. Each arm is a finite path or a ray, with no further branching. With the root and arms marked, this extension is unique up to module unitaries fixing the root, after the given root data are identified.
\end{prop}

At a column the root partition consists of the incoming range projections. At a row it consists of the coordinate projections transported back by~$U_i$. More explicitly, equivalence here means that the vertex unitaries intertwine the factor actions and identify the edge isometries, with their phases chosen consistently. At a fixed row root the unitary is the identity on~$K$, hence also on its induced module.

\begin{proof}
\textit{Starting at a row.}
Let~$P_l$ be the given projections on~$L=L^2(M)\otimes_N K$, with~$W^*P_lW=p_l I_K$. Put~$H_l=P_l L$ and~$V_l=p_l^{-1/2}P_lW:K\to H_l$. These are~$N$-linear isometries, and~$L\to\bigoplus_lH_l$ is exactly the row unitary~\eqref{eq:unitary}, since~$P_l$ commutes with~$M$. Its diagonal frame identity~\eqref{eq:blocks} gives
\begin{equation*}
 \Phi_{H_l}(V_l V_l^*)=\frac1{\lambda p_l}I_{H_l}\,.
\end{equation*}
At each column keep the complementary projection if nonzero. It too has positive scalar expectation by faithfulness.

\textit{Continuing from a column.}
For a projection~$R$ at a column~$H$ with~$\Phi_H(R)=q I_H$, put~$K=RH$ with inclusion~$V:K\to H$, and set~$p=1/(\lambda q)$. If the root is a column, apply this step to every member of its partition. Otherwise use the complement just obtained. There is an~$M$-linear coisometry
\begin{equation*}
 T:L^2(M)\otimes_N K\longrightarrow H\,,\qquad
 T(\widehat x\otimes\xi)=\sqrt p\,xV\xi\,.
\end{equation*}
Indeed the bounded map
\begin{equation*}
 T^*\eta=\sqrt p\sum_a\widehat u_a\otimes V^*u_a^*\eta
\end{equation*}
has adjoint with the asserted formula by~$\sum_a E_N(x^*u_a)u_a^*=x^*$. Then~$TT^*=p\sum_a u_aRu_a^*=I_H$. In particular~$TW=\sqrt p\,V$ gives~$p\le1$.

If~$p=1$, the projection~$T^*T$ fixes~$WK$, hence also its dense~$M$-span. Thus~$T$ is unitary and the row is a leaf. Otherwise let~$H'=\ker T$, let~$P:L^2(M)\otimes_N K\to H'$ be orthogonal projection with codomain~$H'$, and put
\begin{equation*}
 p'=1-p\,,\qquad V'=(p')^{-1/2}PW\,.
\end{equation*}
Since~$P^*P=1-T^*T$, this gives an~$N$-linear isometry and~$(T,P)$ is the required row unitary onto~$H\oplus H'$. As at the initial row, the new column has incoming projection of scalar expectation~$1/(\lambda p')$. If this projection is the identity the arm stops. Otherwise continue with its complement.

\textit{Assembly and uniqueness.}
Use a new vertex at every extension. Restriction and induction preserve finiteness, so all the resulting modules are finite. Every column is exhausted and every row is unitary. The diagonal actions and~\eqref{eq:edge} define a faithful normal expectation, since all coefficients are positive with sum one at each row and the ranges exhaust the columns. The inner product computation preceding Proposition~\ref{prop:edge} gives the commuting square, and the proposition gives nondegeneracy.

For uniqueness, at a row root the coordinate ranges are prescribed by the~$P_l$, and~$U_iW_i$ then determines the edge isometries up to the choice of coordinates on these ranges. A column projection~$R$ identifies its next row with~$RH$ via the edge isometry. The coordinate of that row unitary in the old column must be~$T$. Its remaining coordinate, if present, identifies~$\ker T$ unitarily with the next column and determines~$V'$. The complement is the only possible remaining projection. As the graph is a tree, these choices agree at every vertex.
\end{proof}

For~$\lambda>4$, a projection at a fixed root specifies a line with a marked direction precisely when its expectation is scalar with value in~$[t,1-t]$. Necessity follows from the line weights in Section~\ref{sec:graphs}. Conversely, both initial probabilities lie in this interval and~$F$ in~\eqref{eq:forward} preserves it, so both arms continue indefinitely. If changes of root coordinates are allowed, one takes these projections up to conjugacy by root module unitaries, acting by induction at a row. The scalar specifies the weight profile alone.

\section{Scalar partitions and tree profiles}\label{sec:partitions}

We apply Proposition~\ref{prop:grow} to the scalar partitions of~$E_N$ considered in~\cite[\S 3.4]{Orth} and~\cite[Remark 6.5]{Cac}. Take the root~$K=L^2(N)$. Its induced module is~$L^2(M)$, and the first expectation in~\eqref{eq:rootexp} is~$E_N$ on right multiplications. Thus any scalar partition in~$M$ determines a tree whose root probabilities are precisely its scalar values.

\subsection{Restrictions and existence}

For~$\lambda>4$ let~$\Lambda(M,N)$ consist of the numbers~$q$ for which a projection~$f\in M$ satisfies~$E_N(f)=q\one$. Popa's computation~\cite[Theorem 5.2]{RD} in the notation of~\eqref{eq:rec} is
\begin{equation}\label{eq:relative}
 \Lambda(M,N)\cap\big([0,t]\cup[1-t,1]\big)
 =\{a_n,1-a_n:n\ge0\}\cup\{t,1-t\}\,.
\end{equation}
For extremal inclusions, Theorem~A of the preprint~\cite{Cac} supplies the entire interval~$[t,1-t]$. We use this result for existence of interior values and its consequence at~$1/2$. All restrictions below are independent of that input.

\begin{thm}\label{thm:parts}
Let~$4<\lambda<\lambda_\infty$. A scalar partition for~$E_N$ with at least three members has exactly three. Up to permutation its probabilities are
\begin{equation}\label{eq:triple}
 (1/\lambda,1/\lambda,1-2/\lambda)
\end{equation}
or one of the following exceptional triples,
\begin{equation}\label{eq:othertriples}
 (a_1,a_2,a_n)\quad\text{if }\lambda=\lambda_n\ (n\ge6)\,,\qquad
 (a_1,a_3,a_4)\quad\text{if }\lambda=\lambda_9\,.
\end{equation}
A scalar partition with three members exists if and only if the inclusion is irreducible. In that case~\eqref{eq:triple} always occurs, using~\cite{Cac}.
\end{thm}

\begin{proof}
The tree constructed at~$L^2(N)$ has a branch at its root. By Proposition~\ref{prop:trees} it is a fork or a finite three-armed tree on the exceptional list. A finite arm of length~$k$ forces the initial probability~$a_k$. The two short leaves of the fork therefore give~\eqref{eq:triple}, and the finite trees give~\eqref{eq:othertriples}.

For existence let~$N\subset M$ be irreducible. Take a downward basic construction~$P\subset N\subset M$ with Jones projection~$e_P$~\cite[\S 0, pp.~60--61]{PP}. By duality~$P\subset N$ is irreducible of index~$\lambda$. Applying~\cite[Theorem A and Remark 6.4]{Cac} to~$P\subset N$ gives a projection~$f\in N$ with~$E_P(f)=\one/2$. Then~$u=2f-\one$ is unitary and~$e_Pue_P=0$. The orthogonal projections~$e_P$ and~$ue_Pu^*$ each have expectation~$\lambda^{-1}\one$ onto~$N$. Their complement yields~\eqref{eq:triple}. This construction works at every~$\lambda>4$.

For a reducible inclusion choose~$0<p<1$ in~$N'\cap M$, set~$s=\tau(p)$ and~$d_p=[pMp:Np]$, and define~$d_{1-p}$ likewise. The local index formula~\cite[\S 2.2]{Popa} gives
\begin{equation*}
 \lambda=\frac{d_p}{s}+\frac{d_{1-p}}{1-s}
 \ge\big(\sqrt{d_p}+\sqrt{d_{1-p}}\big)^2\,.
\end{equation*}
A local index greater than one is at least two by the Jones index theorem~\cite[\S 2.1]{Popa}. Since~$\lambda_\infty<3+2\sqrt2$, both indices are one. Thus~$x\mapsto xp$ and~$x\mapsto x(1-p)$ identify~$N$ with the two full corners. This is a locally trivial inclusion, with~$s(1-s)=1/\lambda$. By~\cite[Theorem 5.3]{RD} its relative dimension set misses~$(t,1-t)$. The third entry in~\eqref{eq:triple} lies strictly in that interval, since~$1-2/\lambda=t^2+(1-t)^2$ and~$0<t<1/2$.

It remains to exclude~\eqref{eq:othertriples} in the reducible case. The local index formula also gives~$\tau'(p)=d_p/(\lambda s)=1-s\ne s$~\cite[\S 2.2]{Popa}. Each exceptional triple would produce a finite tree with finite couplings by Proposition~\ref{prop:grow}, contradicting Proposition~\ref{prop:discrepancy}.
\end{proof}

Together with~\eqref{eq:relative} this determines all tuples away from the exceptional indices. A two-member partition has probabilities~$(q,1-q)$ with~$q\in\Lambda(M,N)\setminus\{0,1\}$, and the one-member partition is the identity. Zero projections can be inserted freely. At index~$401/100$ the only positive triple is~$(100,100,201)/401$, and it occurs precisely for irreducible inclusions. No sufficiency for the additional triples in~\eqref{eq:othertriples} is used or asserted.

For an irreducible inclusion at any index in this interval, the maximal number of mutually~$N$-orthonormal unitaries is two. Indeed~$E_N(u_i^*u_j)=\delta_{ij}\one$ makes the~$u_i e_Nu_i^*$ orthogonal in~$M_1$, each with expectation~$\lambda^{-1}\one$ onto~$M$. Three such projections and their nonzero complement would contradict Theorem~\ref{thm:parts} for~$M\subset M_1$. Popa obtained this upper bound on a larger interval~\cite[\S 3.5]{Orth}. The pair~$\one,2f-\one$ with~$E_N(f)=\one/2$ gives equality by~\cite[Remark 6.4]{Cac}.

\begin{cor}\label{cor:approxpart}
Suppose~$[M_m:N_m]\to\lambda\in(4,\lambda_\infty)$ and~$f_{1,m},\ldots,f_{k,m}$ are partitions of unity by projections in~$M_m$, with fixed~$k\ge3$. If for positive~$q_l$,
\begin{equation*}
 \max_{1\le l\le k}\|E_{N_m}(f_{l,m})-q_l\one\|_{2,\tau_m}\longrightarrow0\,,
\end{equation*}
then~$k=3$ and the tuple satisfies~\eqref{eq:triple} or~\eqref{eq:othertriples} at~$\lambda$.
\end{cor}
\begin{proof}
Take tracial ultraproducts along a free ultrafilter. The two ultraproducts are factors. Indeed in a finite factor the distance in~$L^2$ to the trace scalar is bounded by the supremum of~$\|ux-xu\|_2$ over unitaries~$u$, by taking the minimum-norm element of the closed convex hull of the conjugates. One can choose such unitaries coordinate by coordinate to detect any nonscalar central class. The coordinate expectations induce the trace-preserving expectation by~$L^2$-contractivity and the trace pairing.

Write~$\lambda_m=[M_m:N_m]$. Choose right bases of size~$\lceil\lambda_m\rceil$ with operator norms at most~$\sqrt{\lambda_m}$~\cite[\S 2.4]{Popa}. Pad with zeros to a common size. Their classes satisfy both identities in~\eqref{eq:frame} with~$\lambda$ in the second. The reconstruction identity makes them a finite frame, and taking the module trace of its resolution of the identity gives the index~$\sum_a\tau(u_a^*u_a)=\lambda$. The projection classes now form a scalar partition with the stated positive probabilities, so Theorem~\ref{thm:parts} applies.
\end{proof}

\subsection{Realization for a fixed inclusion}

\begin{cor}\label{cor:profiles}
At every finite index~$\lambda>4$, the given inclusion admits finite-coupling representations on rays of either coloring and on lines with a pure exponential weight. If the inclusion is irreducible, every line profile and the fork of either coloring occur with finite couplings, using~\cite{Cac}.
\end{cor}
\begin{proof}
Use either root in~\eqref{eq:roots}, taking~$K=L^2(N)$ or~$H=L^2(M)$. Starting with the identity gives a ray, since~$F$ in~\eqref{eq:forward} maps~$[1-t,1]$ into itself. A pair with probabilities~$(t,1-t)$ exists by~\eqref{eq:relative} for both root inclusions. Both probabilities are fixed by~$F$, so the construction runs indefinitely in both directions and~\eqref{eq:pr} gives a pure exponential.

For the weight~$h_n=a e^{n\alpha}+b e^{-n\alpha}$ the required probability to the right at zero is
\begin{equation*}
 q=\frac{a e^\alpha+b e^{-\alpha}}{\delta(a+b)}\in[t,1-t]\,.
\end{equation*}
If the inclusion is irreducible, choose a projection with that scalar expectation at the root by~\cite[Theorem A]{Cac}. The recursion~$F$ preserves~$[t,1-t]$, so neither arm stops, and the probability at zero determines the profile up to scale. Finally, apply the construction of~\eqref{eq:triple} to the chosen root inclusion. Each initial probability~$1/\lambda$ ends at a leaf, while~$1-2/\lambda\in(t,1-t)$ gives an infinite arm. This produces the fork.
\end{proof}

In particular, for each fixed inclusion satisfying the hypotheses of Theorem~C, $L(\lambda)$ is the largest lower bound for~$\Gamma$ uniform over its representations. Indeed, choose a minimizing~$m$ in~\eqref{eq:cm} for~$\eta=2\alpha$ and realize the line~$h_n=\cosh(n\alpha)$ with a projection of scalar expectation~$1/2$ at zero. For odd~$m$ take zero to be a column, and for even~$m$ take it to be a row. The columns at~$-(m-1),-(m-3),\ldots,m-1$ then form a centered interval. Equations~\eqref{eq:interval} and~\eqref{eq:coarea} give equality. If~$M$ is hyperfinite, \eqref{eq:restricted} gives the same sharpness for the restricted state norm. This argument gives no upper bound for the minimum defect on all of~$\M$.

\section{Periodic regrouping and nontracial cycles}\label{sec:cycles}

\subsection{From the line to a cycle}

The two endpoint probabilities in~\eqref{eq:relative} allow a change of the atomic algebras while the factors~$N\subset M$ stay fixed. The pure exponential line has periodic transition probabilities, although its trace weights are not periodic.

\begin{prop}\label{prop:cycles}
For every finite-index inclusion with~$\lambda>4$, each even cycle, including the double edge, occurs as the graph of a nontracial representation. All its couplings are infinite.
\end{prop}
\begin{proof}
Take the line from Corollary~\ref{cor:profiles} with forward probability~$r=1-t$ and label its vertices by~$\mathbb Z$, with even vertices rows. For an even period~$2m\ge2$, replace the spaces at vertices in a residue class by their Hilbert direct sum with the direct sum action of the corresponding factor. Use the full algebra of bounded operators on each new space.

For each new row, take the direct sums of the old forward isometries and of the old backward isometries, respectively. Assign them probabilities~$r$ and~$1-r$. The incoming ranges are orthogonal and exhaust each column, even when the two target columns coincide. Induction commutes with direct sums by the elementary tensor formula. After permuting summands, the new row map~\eqref{eq:unitary} is the direct sum of the old unitaries because the probabilities are constant. Proposition~\ref{prop:edge} gives nondegeneracy. The cycle argument in Section~\ref{sec:graphs} uses only~$\lambda>4$, and proves both nontraciality and infinitude of the couplings.
\end{proof}

\begin{cor}\label{cor:double}
Suppose~$N\subset M$ is extremal of finite index~$\lambda>4$. There is a representation in
\begin{equation*}
 B(K)\otimes\one\ \subset\ B(K)\bar\otimes M_2(\C)\,,\qquad
 \E=\mathrm{id}\otimes\omega_r\,,\qquad
 \omega_r(X)=rX_{11}+(1-r)X_{22}\,,
\end{equation*}
where~$r=1-t$ and the range is identified with the first algebra. The unital~$C^*$-algebra generated by~$M$ and~$\one\otimes M_2(\C)$ has no tracial state.
\end{cor}
\begin{proof}
Use the double edge to identify the column with~$K\oplus K$. For the first diagonal matrix unit~$P$, Lemma~\ref{lem:two} gives~$\Phi(P)=(1-r)\one$. A tracial state on the generated algebra would give~$P$ value~$1/2$ by equivalence of the two diagonal matrix units. As~$P$ commutes with~$N$, Lemma~\ref{lem:central} gives the value~$1-r<1/2$.
\end{proof}

Regrouping adds all operators between distinct old summands of the same residue class. In the enlarged block the corresponding rank-one projections must have equal trace. Along the original line their required trace weights differ by a factor~$e^{2m\alpha}$ after one period, which is precisely the obstruction to retaining the trace.

\subsection{Why extremality matters}

For a locally trivial inclusion the same two edge probabilities give a different answer to the hypertrace question. Here we use the commuting square and state definitions of Section~\ref{sec:intro} without the extremality assumption.

\begin{prop}\label{prop:local}
Let~$M$ be hyperfinite and let~$N\subset M$ be locally trivial of index~$\lambda>4$. There is a nondegenerate double-edge representation admitting an~$M$-central, $\E$-invariant state, even though~$\Gamma=2\tanh\alpha>0$.
\end{prop}
\begin{proof}
Let~$p$ and~$q=\one-p$ be the complementary projections in~$N'\cap M$ with~$Np=pMp$ and~$Nq=qMq$. Label them so that~$\tau(p)=t$ and~$\tau(q)=1-t$ by the local index formula. On~$H=L^2(M)\otimes\ell^2(\mathbb N)$, identify both~$pH$ and~$qH$ with the same~$N$-module~$K$. Indeed each is a countably infinite sum of copies of a nonzero finite~$N$-module, hence isomorphic to a countably infinite sum of standard modules by comparison. Use
\begin{equation*}
 \N=B(K)\otimes\one\subset \M=B(H)\,,\qquad
 \E(X)=t X_{pp}+(1-t)X_{qq}
\end{equation*}
in these coordinates, embedding the output diagonally. For~$x\in M$ write~$exe=x_e e$ with~$x_e\in N$ for~$e=p,q$. Pairing with~$N$ under~$\tau$ gives~$E_N(x)=t x_p+(1-t)x_q$, as required.

To check nondegeneracy take~$X\in eB(H)f$ for~$e,f\in\{p,q\}$. Choose finitely many~$v_a\in eMf$ with~$\sum_a v_av_a^*=e$ by cutting~$e$ into projections of trace at most~$\tau(f)$ and using comparison. Choose~$Y_a\in\N$ with~$fY_af=v_a^*X$. Then~$X=\sum_a v_aY_a$. This works for all four blocks.

For~$e=p,q$, normalized restriction
\begin{equation*}
 \mathcal R_e(\varphi)=\tau(e)^{-1}\varphi|_{eB(H)e}
\end{equation*}
is an affine homeomorphism from~$\mathcal S_M$ onto the space of~$eMe$-central states of~$eB(H)e$, for the weak-star topologies. To see this, choose~$v_a\in Me$ with~$\sum_a v_av_a^*=\one$ as above. The inverse sends~$\psi$ to
\begin{equation*}
 \varphi(X)=\tau(e)\sum_a\psi(v_a^*Xv_a)\,.
\end{equation*}
This is a state since~$\psi$ restricts to the normalized trace on~$eMe$. For~$m\in M$, insert~$\sum_b v_bv_b^*$ between~$m$ and~$X$ in~$\varphi(mX)$ and move~$v_a^*mv_b\in eMe$ to the right inside~$\psi$. Summing gives~$\varphi(Xm)$. For~$X=eXe$ move~$v_a^*e$ to the right to obtain~$\varphi(X)=\tau(e)\psi(X)$. The opposite composition is the identity by~$M$-centrality.

Since~$eMe=Ne$, both target spaces identify with the same space of~$N$-central states on~$B(K)$. Hyperfiniteness gives~$\mathcal S_M\ne\varnothing$ by the averaging argument at the end of Section~\ref{sec:bounds}. The continuous affine map~$\mathcal R_p^{-1}\mathcal R_q$ on this compact convex set has a fixed point~$\varphi$, obtained as a cluster point of Ces\`aro averages of any orbit. Its two normalized corner states agree, and~$M$-centrality makes it vanish on the off-diagonal blocks. Hence~$\varphi\circ\E=\varphi$. 
There is only one column, so the laws in~\eqref{eq:laws} are~$a=(t,1-t)$ and~$b=(1-t,t)$. Thus~$\Gamma=2(1-2t)=2\tanh\alpha$. In fact~$\varphi(p)=t$ whereas~$\Phi(p)=(1-t)\one$ by Lemma~\ref{lem:two}. This is exactly where the conclusion of Lemma~\ref{lem:central} fails.
\end{proof}

For every~$\lambda>4$ one can choose a projection of trace~$t$ in the separable hyperfinite~$\II$ factor. Its corner and the complementary corner are isomorphic hyperfinite~$\II$ factors. Their diagonal subfactor is locally trivial~\cite[\S 3.1]{RD}, \cite[Remark 7.2]{Cac}. Thus the same double edge with~$\|G\|^2=4<\lambda$ excludes a hypertrace in the extremal case and admits one in this locally trivial example.

\end{document}